\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,textwidth=154mm,top=29mm,bottom=29mm,
            headheight=15pt,headsep=13pt,footskip=27pt]{geometry}
\usepackage{microtype,fancyhdr,xcolor,booktabs}
\definecolor{ink}{RGB}{28,57,79}
\definecolor{external}{RGB}{10,82,139}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=external,urlcolor=external,
            bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={An additive bound for Reed's coloring conjecture},
  pdfsubject={An O(n to the power 2/3) error term for ordinary and list coloring},
  pdfkeywords={graph coloring, list coloring, clique number, maximum degree, recoloring}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\lab}{\lambda}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\outdeg}{d^+}
\newcommand{\cP}{\mathcal P}
\hypersetup{
  pdfauthor={Yangyang Cheng, Laihao Ding, Suyun Jiang}
}

\begin{document}

\thispagestyle{plain}

\begin{center}

  {\fontsize{17.25}{21}\selectfont\bfseries
  An additive bound for Reed's coloring conjecture\par}

  \vspace{14pt}

  \renewcommand{\thefootnote}{\fnsymbol{footnote}}

  {\large
  Yangyang Cheng\footnote{
    Fakult\"at f\"ur Informatik und Mathematik,
    Universit\"at Passau, Innstra{\ss}e 41,
    94032 Passau, Germany.
    Email: \texttt{yangyang.cheng@uni-passau.de}.
  }
  \qquad
  Laihao Ding\footnote{
    School of Mathematics and Statistics, and Key Laboratory
    of Nonlinear Analysis \& Applications (Ministry of Education),
    Central China Normal University, Wuhan 430079, China.
    Supported by the Fundamental Research Funds for the
    Central Universities (CCNU25JCPT031, XJ2026006601).
    Email: \texttt{dinglaihao@ccnu.edu.cn}.
  }
  \qquad
  Suyun Jiang\footnote{
    School of Artificial Intelligence, Jianghan University,
    Wuhan, Hubei, China.
    Supported by Hubei Provincial Natural Science Foundation
    of China (2025AFB666), National Natural Science Foundation
    of China (11901246).
    Email: \texttt{jiang.suyun@163.com}.
  }
  \par}

  \vspace{10pt}

  {\small\itshape
  First draft 14 December 2026\quad$\cdot$\quad
Revised 21 December 2026\par}

\end{center}

\setcounter{footnote}{0}

\begin{abstract}

We use recoloring paths to prove the bound
$\ch(G)\leq(\Delta(G)+\omega(G))/2+O(n^{2/3})$ on the list chromatic
number of an $n$-vertex graph. The error is uniform over all such graphs.
Starting from a partial list coloring of maximum cardinality, we count
directed paths whose vertices have distinct color labels. The key step
bounds the number of possible preceding labels for a fixed terminal vertex
and a fixed sequence of colors. Two nonadjacent witnesses with different
labels would allow a simultaneous recoloring that gains one colored vertex.
Counting the paths in both directions gives explicit bounds for ordinary
and list coloring.
\end{abstract}

\section{Introduction}

All graphs are finite, simple, and nonempty. Write $n=|V(G)|$,
$\Delta=\Delta(G)$, and $\omega=\omega(G)$ for the order, maximum degree,
and clique number of $G$. Reed~\cite{Reed} conjectured that the chromatic
number satisfies
\[
  \chi(G)\leq \ceil{\frac{\Delta+1+\omega}{2}}.
\]
A list assignment $L$ gives each vertex $v$ a finite set $L(v)$ of
permitted colors. The list chromatic number $\ch(G)$ is the least $m$
such that every assignment with $|L(v)|\geq m$ for all $v$ admits a proper
coloring from the lists. Kelly and Postle~\cite{KP} proposed a local
list version of Reed's conjecture. For ordinary coloring, Peng and
Wu~\cite{PW} report the estimate $\chi(G)\leq\Delta/2+o(n)$ when
$\omega=o(n)$ and $\Delta\geq cn$ for a fixed $c>0$.

\begin{theorem}\label{thm:main}
Let $p=\ceil{n^{1/3}}$ and $r=\ceil{(\Delta+\omega)/2}$. Then
\[
    \chi(G)\leq r+6p^2
    \qquad\text{and}\qquad
    \ch(G)\leq r+8p^2.
\]
\end{theorem}

In particular, $\chi(G)\leq\ch(G)\leq(\Delta+\omega)/2+o(n)$,
with no restriction on the ratios $\Delta/n$ and $\omega/n$.
The error is measured in terms of the order of the graph and can
exceed $\Delta$ in sparse graphs.

A partial $L$-coloring is a proper coloring of an induced subgraph
using a permitted color at each of its vertices. Its cardinality is the
number of vertices it colors. Both bounds follow from the same statement.

\begin{proposition}\label{prop:partial}
With $p,r$ as in Theorem~\ref{thm:main}, put $k=r+4p^2$.
If $|L(v)|\geq k$ for every $v$, then $G$ has a partial $L$-coloring
leaving fewer than $2p^2$ vertices uncolored.
\end{proposition}

The companion repository~\cite{Lean} contains Lean~4 proofs of
Theorem~\ref{thm:main}, Proposition~\ref{prop:partial}, and the uniform
asymptotic bound. The \hyperref[sec:lean]{formal verification section}
links each result to its Lean declaration.

\section{Recoloring paths}

We begin the proof of Proposition~\ref{prop:partial}. We may assume $p\geq2$,
since the one-vertex case is immediate. Trim each list to size $k$ and
fix a partial $L$-coloring $\varphi$ of maximum cardinality. Write $U$
for its set of uncolored vertices. Suppose, for a contradiction, that
\begin{equation}\label{eq:U}
    |U|\geq 2p^2.
\end{equation}
For each color $c$ in the union of the lists, let $C_c$ be its color
class under $\varphi$, possibly empty. Give each colored vertex its
color as a label. Give the vertices of $U$ distinct private labels
outside the union of the lists. Denote the label of $v$ by $\lab(v)$
and the set of labels on a path $P$ by $\lab(P)$.

We adapt the directed edges of Rabern's lonely graph~\cite[Definition~2]{Rabern}
to partial list colorings. Write $N_G(u)$ for the open neighborhood of $u$.
Define a digraph $D$ on $V(G)$ by
\begin{equation}\label{eq:arc}
 u\to v\quad\Longleftrightarrow\quad
 v\notin U,\quad \varphi(v)\in L(u),\quad
 N_G(u)\cap C_{\varphi(v)}=\{v\}.
\end{equation}
Each vertex has at most one outneighbor of any given label. All arcs,
classes, and labels refer to the fixed coloring $\varphi$ throughout.

Call a directed path \emph{rainbow} if its vertex labels are pairwise
distinct. If $P=(v_0,\ldots,v_t)$ is rainbow with $v_0\in U$, we can
leave $v_t$ uncolored without changing the cardinality of the coloring.
For $i=1,\ldots,t$, transfer the original color of $v_i$ to $v_{i-1}$,
uncoloring $v_i$. The target class at each step is untouched by previous
steps, so~\eqref{eq:arc} makes the transfer legal. We call this operation
\emph{exposing} $v_t$ along $P$. A path of length zero requires no change.

Define $R_0=U$ and, for $0\leq i<p$, let
\begin{equation}\label{eq:reach}
 R_{i+1}=R_i\cup
 \bigl\{v:\bigl|\{\lab(u):u\in R_i,\ u\to v\}\bigr|\geq4p\bigr\}.
\end{equation}
The threshold counts distinct labels. It ensures that one can expose a vertex
while leaving a prescribed collection of color classes unchanged. We will
use this freedom to expose two vertices at once.

\begin{lemma}[Avoiding prescribed labels]\label{lem:avoid}
Let $v\in R_p$ and let $F$ be a set of at most $2p+1$ labels with
$\lab(v)\notin F$. There is a rainbow path $P$ of length at most $p$
from $U$ to $v$ with $\lab(P)\cap F=\varnothing$.
\end{lemma}

\begin{proof}
Build the path backwards from $v$. At a vertex whose first occurrence
is in $R_j$ with $j>0$, there are at least $4p$ distinct predecessor
labels in $R_{j-1}$. Exclude $F$ and the labels already on the path.
Before any backward step the path has at most $p$ vertices, so at most
$3p+1<4p$ labels are excluded. Choose a predecessor with a remaining
label. The index of first occurrence strictly decreases, so we reach
$R_0$ within $p$ steps.
\end{proof}

\section{A subdigraph of large minimum outdegree}

For $v\in R_p$, apply Lemma~\ref{lem:avoid} with $F=\varnothing$ and
expose $v$. The resulting coloring still has maximum cardinality.
Thus each color in $L(v)$ must occur on a neighbor of $v$ in that
coloring, or we could color $v$ as well. At most $p$ color classes
have changed. Hence, in the original coloring, at least $k-p$ colors
of $L(v)$ occur on neighbors of $v$.

Let $a$ and $b$ count the colors in $L(v)$ occurring on exactly one
and on at least two neighbors of $v$, respectively. Then $a+b\geq k-p$
and $a+2b\leq\Delta$. By~\eqref{eq:arc},
\begin{equation}\label{eq:degree}
 \outdeg_D(v)=a\geq 2(k-p)-\Delta
 \geq \omega+8p^2-2p\qquad (v\in R_p).
\end{equation}
This bounds the outdegree in $D$, but some outneighbors may lie outside
$R_p$. To iterate the estimate along a path, we need many outneighbors
that can themselves be exposed. We obtain this by discarding a small
number of labels from one of the sets in~\eqref{eq:reach}.

\begin{lemma}\label{lem:prune}
There is a nonempty set $Q\subseteq R_p$ with
$\delta^+(D[Q])\geq\omega+3p^2-2p$.
\end{lemma}

\begin{proof}
Since $\sum_{i=0}^{p-1}|R_{i+1}\setminus R_i|\leq n\leq p^3$, choose
$i<p$ with $|R_{i+1}\setminus R_i|\leq p^2$. For each label $c$
represented in $R_i$, put
\[
 B_c=\{x\notin R_{i+1}:\text{some }u\in R_i
          \text{ satisfies }\lab(u)=c\text{ and }u\to x\}.
\]
Each $x\notin R_{i+1}$ belongs to fewer than $4p$ of these sets
by~\eqref{eq:reach}. Thus $\sum_c |B_c|\leq4pn$. Let
$\mathcal B=\{c:|B_c|>2p^2\}$. It follows that
\[
       |\mathcal B|<\frac{4pn}{2p^2}\leq 2p^2.
\]
Set $Q=\{u\in R_i:\lab(u)\notin\mathcal B\}$. By~\eqref{eq:U}, at
least one of the distinct private labels on $U$ survives, so $Q$ is
nonempty.

Fix $v\in Q$. Its outneighbors outside $R_{i+1}$ lie in
$B_{\lab(v)}$, a set of size at most $2p^2$. At most $p^2$ more lie
in $R_{i+1}\setminus R_i$. Finally, each label in $\mathcal B$ accounts
for at most one outneighbor of $v$ in $R_i\setminus Q$, irrespective
of the size of its class. Subtracting these losses from~\eqref{eq:degree}
gives
\[
     \outdeg_{D[Q]}(v)\geq
     \omega+8p^2-2p-(2p^2+p^2+2p^2)
     =\omega+3p^2-2p. \qedhere
\]
\end{proof}

We now fix such a set $Q$. At each of the first $p$ steps of a
rainbow path in $D[Q]$, previously used labels rule out at most $p$
outneighbors. This gives many forward extensions. The next section
bounds the number of ways to extend a sequence of labels backwards.

\section{Two paths with a common sequence of colors}

Fix a terminal vertex $x\in Q$ and an ordered sequence of distinct
colors $c_1,\ldots,c_s$, where $1\leq s\leq p$ and $c_s=\lab(x)$.
A vertex $y\in Q$ is a \emph{possible predecessor} if $D[Q]$ contains
a rainbow path
\[
  y\to v_1\to\cdots\to v_s=x,\qquad
  \lab(v_j)=c_j\quad(1\leq j\leq s).
\]
The intermediate vertices may depend on $y$. This distinction matters
when counting paths from their terminal vertices.

\begin{lemma}[Predecessor labels]\label{lem:merge}
Any two possible predecessors with distinct labels are adjacent in $G$.
Consequently, there are at most $\omega$ possible predecessor labels.
\end{lemma}

\begin{proof}
Suppose that two possible predecessors $y,z$ have distinct labels and
are nonadjacent. Choose
witnessing paths
\[
 \begin{aligned}
   y=a_0&\to a_1\to\cdots\to a_s=x,\\
   z=b_0&\to b_1\to\cdots\to b_s=x,
 \end{aligned}
 \qquad \lab(a_j)=\lab(b_j)=c_j\quad(1\leq j\leq s).
\]
Write $S=\{c_1,\ldots,c_s\}$. Neither $\lab(y)$ nor $\lab(z)$ lies
in $S$. We first expose $y$ and $z$ simultaneously while leaving
every class indexed by $S$ unchanged.

By Lemma~\ref{lem:avoid}, there is a path $P_y$ from $U$ exposing $y$
and avoiding $S\cup\{\lab(z)\}$. Apply the lemma again to obtain a
path $P_z$ exposing $z$ and avoiding $S\cup\lab(P_y)$. The latter set
omits $\lab(z)$ and has size at most $p+(p+1)=2p+1$. The two paths
have disjoint label sets, so they have distinct starting vertices
and use disjoint sets of color classes. The two operations therefore
preserve cardinality and leave the classes $C_{c_j}$ unchanged.

Let $t=\min\{j\geq1:a_j=b_j\}$, which exists because $a_s=b_s=x$.
For $j=1,\ldots,t$, replace the class of color $c_j$ by
\begin{equation}\label{eq:merge}
 C'_{c_j}=\bigl(C_{c_j}\setminus\{a_j,b_j\}\bigr)
             \cup\{a_{j-1},b_{j-1}\}.
\end{equation}
At step $j$ the two incoming vertices are uncolored. They are
nonadjacent by assumption for $j=1$, and for $j>1$ they belonged to
the same original class $C_{c_{j-1}}$. By~\eqref{eq:arc}, both lists contain $c_j$ and
\[
 N_G(a_{j-1})\cap C_{c_j}=\{a_j\},\qquad
 N_G(b_{j-1})\cap C_{c_j}=\{b_j\}.
\]
Neither incoming vertex conflicts with any retained member of the class. Each target class is used only once.
For $j<t$ the operation exposes $a_j$ and $b_j$ for the next step.
Thus~\eqref{eq:merge} gives a proper partial $L$-coloring at every step.

For $j<t$ we remove two vertices and insert two. At $j=t$ we remove
just one vertex and insert two distinct vertices. This contradicts
maximum cardinality. Taking one representative of each possible
predecessor label now gives a clique, proving the bound.
\end{proof}

\section{Counting paths and completing the coloring}\label{sec:count}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:partial}]
Let $\cP$ denote the rainbow paths of length $p$ in $D[Q]$.
Starting at any vertex, we lose at most $p$ choices to previously
used labels at each step. Lemma~\ref{lem:prune} therefore leaves at least
$\omega+3p^2-3p\geq\omega+p^2$ choices, since $p\geq2$. Thus
\begin{equation}\label{eq:lower}
     |\cP|\geq |Q|(\omega+p^2)^p.
\end{equation}
Conversely, fix the endpoint $v_p$ of a path $(v_0,\ldots,v_p)$.
Choose the labels of $v_{p-1},\ldots,v_1$ in this order.
For every suffix already chosen, Lemma~\ref{lem:merge} gives at most
$\omega$ choices for the preceding label. Once the labels and $v_0$
are specified, the entire path is determined by~\eqref{eq:arc}, since
each vertex has at most one outneighbor of a specified label. Hence
$|\cP|\leq |Q|^2\omega^{p-1}$. Combining this with~\eqref{eq:lower}
and using $\omega\geq1$ gives
\[
 n\geq |Q|\geq\frac{(\omega+p^2)^p}{\omega^{p-1}}
 \geq \omega+p^3>n,
\]
where the penultimate inequality uses the first two terms of the
binomial expansion. This contradiction proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For ordinary coloring, assign every vertex the same $k=r+4p^2$ colors.
Apply Proposition~\ref{prop:partial} and give each remaining vertex a
distinct new color. This uses at most $r+6p^2$ colors.

For list coloring, trim the lists to size $K=r+8p^2$. If $p\leq8$,
then $K\geq p^3\geq n$ and greedy coloring suffices. For $p\geq9$,
independently reserve each distinct color in the union of the lists
with probability $3p^2/K$. A color is reserved everywhere it occurs.
For each vertex $v$, the number $X_v$ of reserved colors in its list
is binomial with mean $3p^2$. The Chernoff bound and the union bound give
\[
 \Pr\bigl(\exists v:\, |X_v-3p^2|\geq p^2\bigr)
 \leq 2n e^{-p^2/9}\leq 2p^3 e^{-p^2/9}<1 .
\]
Fix a choice with at least $2p^2$ reserved colors and at least $k$
unreserved colors per list. Apply Proposition~\ref{prop:partial} to
the unreserved lists. Fewer than $2p^2$ vertices remain, so we can
greedily give them distinct reserved colors. This completes the proof.
\end{proof}

\section*{Formal verification}\label{sec:lean}
\addcontentsline{toc}{section}{Formal verification}

The project~\cite{Lean} uses Lean~4.24.0 and Mathlib~v4.24.0. Each
declaration below links to its statement in \texttt{Reed/Equivalence.lean}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
\textbf{Result} & \textbf{Lean declaration} \\
\midrule
Theorem~\ref{thm:main}
 & \href{https://github.com/SuyunJiang/Reed-Coloring-Conjecture/blob/9c91baa5f8f1358dfb8ee1518535fce0a2ccf75b/lean/Reed/Equivalence.lean\#L121}{\texttt{Reed.theorem1\_finite}} \\
Proposition~\ref{prop:partial}
 & \href{https://github.com/SuyunJiang/Reed-Coloring-Conjecture/blob/9c91baa5f8f1358dfb8ee1518535fce0a2ccf75b/lean/Reed/Equivalence.lean\#L133}{\texttt{Reed.proposition2\_finite}} \\
Uniform asymptotic bound
 & \href{https://github.com/SuyunJiang/Reed-Coloring-Conjecture/blob/9c91baa5f8f1358dfb8ee1518535fce0a2ccf75b/lean/Reed/Equivalence.lean\#L147}{\texttt{Reed.corollary\_finite}} \\
\bottomrule
\end{tabular*}
\end{center}

The main Lean proof counts paths from a single starting vertex and
selects the reserve set by conditional expectations. Supplementary
proofs establish the
\href{https://github.com/SuyunJiang/Reed-Coloring-Conjecture/blob/9c91baa5f8f1358dfb8ee1518535fce0a2ccf75b/lean/Reed/PathChecks.lean\#L227}{path counts}
over all starting vertices and the
\href{https://github.com/SuyunJiang/Reed-Coloring-Conjecture/blob/9c91baa5f8f1358dfb8ee1518535fce0a2ccf75b/lean/Reed/Probability.lean\#L107}{probability estimate}
used in Section~\ref{sec:count}. See \texttt{lean/README.md} for build
instructions and details of the kernel replay.

\section*{AI Disclosure}
\addcontentsline{toc}{section}{AI Disclosure}

This manuscript was generated by ChatGPT, an artificial
intelligence model developed by OpenAI. Theorem~\ref{thm:main}, Proposition~\ref{prop:partial}, and the
uniform asymptotic bound have been formalized in Lean~4.
We are currently
reviewing, revising, and organizing its contents. 
This preliminary draft is made publicly available to
facilitate open academic discussion and exchange.

The mathematical arguments, proofs, and conclusions
presented herein have not yet been fully verified and
may contain errors or omissions. We welcome constructive
feedback and independent verification.

We plan to submit a revised and systematically organized
version of this manuscript later.

\end{document}